\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=22mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenleftex}{239C}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenrightex}{239F}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{bracerighttp}{23AB}
  \pdfglyphtounicode{bracerightmid}{23AC}
  \pdfglyphtounicode{bracerightbt}{23AD}
  \pdfglyphtounicode{braceex}{23AA}
\fi
\usepackage{xcolor}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{First-order truth from ordinal games}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={First-Order Truth from Ordinal Games with Errors},
  pdfkeywords={Satisfaction, ordinal games, relative constructibility, reflection, quantifier rank}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}

\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\newcommand{\CT}{\mathsf{T}}
\newcommand{\Sat}{\operatorname{Sat}}
\newcommand{\Def}{\operatorname{Def}}
\newcommand{\PP}{\mathcal P}
\newcommand{\qr}{\operatorname{qr}}
\begin{document}
\title{First-Order Truth from Ordinal Games with Errors}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
We study two games on a union of limit levels of the definability
hierarchy over a transitive set. The only moves are ordinal heights.
Under the full rules of either game a defender can force infinitely
many successes on every play exactly when the union satisfies ZF.
Every such strategy uniformly defines first-order satisfaction,
and satisfaction defines an error-free strategy. In the window game,
requiring one representative across all rows detects all internal
subsets of the challenged level already at depth zero. Allowing the
representative to vary with the row removes Power Set from the
characterization while retaining Separation and Collection.
We distinguish the games by the finite information needed to certify
truth. In the window game a uniform test using a finite fragment of
a strategy exists for perfect strategies and fails as soon as one
error per play is allowed. In the game that retains the last accepted
level, such a test works even for strategies guaranteeing only
infinitely many successes.
\end{abstract}



\section{Introduction}

What can one learn from a strategy whose only instructions are to
go higher in a hierarchy of sets? Suppose that the players never exchange a
formula, a truth value or a witness. They choose ordinal bounds, and a
fixed first-order test of the selected domains decides each trial.
Even an instruction that leads to a failed trial can be part of a
winning strategy. Our question is whether such a strategy supplies
enough information to evaluate every formula with parameters.

We work with a union $M$ of limit levels of the definability hierarchy
starting at a transitive set $B$. Section~\ref{sec:setup} specifies the
levels. Their ordinal heights are the legal moves. All games and
strategies are sets in the surrounding universe. We study first-order
definability over $(M,\in)$ with the graph of a strategy as an extra
predicate. The construction of $M$ supplies elementary closure properties.
Whether $M$ satisfies the stronger axioms is part of the question.

\subsection{Results}

Let $\CT$ consist of Extensionality, Empty Set, Pairing, Union,
Infinity, Foundation, full Separation and Collection in the membership
language, with parameters. Collection asks for a single set containing
a witness for each input in a given set whenever witnesses exist.
Replacement follows by Separation. Adding Power Set gives ZF.
All occurrences of satisfaction refer to the ordinary membership
language, with finite assignments. We use strategies as external graph predicates.
All uniform definitions
allow the two hierarchy parameters $B,A_0$ specified below.

\Needspace{18\baselineskip}
\begin{theorem}[Summary]\label{thm:summary}
For each of the games below the following four conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The indicated theory holds in $M$.
\item The defender has a strategy succeeding at every trial.
\item The defender has a strategy making only finitely many errors on each play.
\item The defender has a strategy succeeding infinitely often on each play.
\end{enumerate}
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Game & Rule & Theory\\
\midrule
Window, \S\ref{sec:game} & One representative for all rows & ZF\\
& A representative for each row & $\CT$\\
Persistent, \S\ref{sec:persistent} & With the subset test & ZF\\
& Without the subset test & $\CT$\\
\bottomrule
\end{tabular}
\end{center}
If \textup{(i)} fails, one opponent strategy bounds the total number
of successes by a fixed integer. From any strategy in \textup{(iv)}
one can uniformly define $\Sat_M$. Conversely $\Sat_M$ uniformly
defines a strategy in \textup{(ii)}.
\end{theorem}

The equivalences concern existence. They allow different strategies.
In particular the same criterion covers the case where for each $n$
a separate strategy guarantees at least $n$ successes.
We make no claim that the ambient axioms alone supply a transitive
set model of ZF. Example~\ref{ex:strict} gives a concrete setting
for the two rules associated with $\CT$.
The proofs for the window games are Theorems~\ref{thm:game}
and~\ref{thm:truth}. The persistent games are treated in
Theorems~\ref{thm:pers} and~\ref{thm:recover}.

Two features distinguish these results. First, the quantifier order
in a single trial controls the set theory being tested.
Theorem~\ref{thm:zero} explains this at depth zero by testing
a single membership bit at a position chosen on each retained row. Second, the information
needed from a strategy depends on which past choices affect later trials.
In the window game any prescribed finite legal fragment of a strategy
can be incorporated in a strategy with a finite error bound. Even the
family allowing just one error per play obstructs uniform finite
certification. In the persistent game earlier successes constrain later ones. Theorem~\ref{thm:cert}
identifies the resulting distinction for a single certificate test
required to work across a whole family of strategies.

\subsection{Related work}

Gitman and Hamkins \cite[Lemma~3.1 and Theorem~3]{GH} derive
satisfaction from strategies in truth-telling games. The interrogator
can ask about assertions, and the truth-teller must respect the Tarski
conditions. In the ordinary game, asking about a formula on
the first move already gives the correct answer from a winning
truth-teller. Their countdown construction also handles answers whose
reliability depends on the time available. Gitman et al.\
\cite[Theorem~27]{GHHSW} use an ordinal clock alongside infinitary
truth queries. Here each ordinal is a bound on a comparison domain.
The rules do not use an enumeration of $M$ to encode questions or
answers as ordinals. Failure leaves the comparison depth unchanged,
and play tests the theory of the underlying set.

The connection with reflection has a second source. L\'evy
\cite[Theorem~6]{Levy} shows, over his base theory $S$, that a
reflection scheme is equivalent to Replacement together with Infinity. Our comparison at a fixed depth
concerns all finite tuples at once. The distinction between
Collection and Replacement in the absence of Power Set is important
\cite{GHJ}. Reflection can fail in set theory without Power Set
even with Collection \cite[\S11]{FGK}. The positive argument here
uses the definable well-ordered family of cuts to iterate closure
under witnesses. Gitman \cite[pp.~1--2]{Git} explains why this
iteration needs attention in the absence of Power Set.

The finite codes below are the familiar bounded-rank types for
a finite relational language \cite[Theorem~3.15]{Libkin}.
Evaluation along increasing domains has several precedents.
Quinsey \cite[Chapter~I, Lemma~1.2]{Qui} develops Kripke's notion of
fulfilment. Eberl \cite[Proposition~4.12 and Theorem~4.20]{Eberl}
relates truth in the union to evaluation at adequate stages and
restricts the stages needed for a finite set of formulas. Here a
single chain of cuts handles all finite arities at a given rank.
Each step preserves the full set of one-coordinate extension codes.
The players can enforce or refute a proposed bound by their choices
of later cuts.

Two further comparisons concern the proofs. Producing a surjection
from the appearance of a new subset has a precedent in fine-structural
acceptability. Section~\ref{sec:local} explains which part of this
argument is needed for our hierarchy. Quinsey
\cite[Chapter~VI, proof of Lemma~6.5, Claim~2]{Qui} extends suitable
restricted strategies to winning strategies in a semantic game for
a specified infinitary sentence. In Section~\ref{sec:finite} the game
is fixed independently of the input formula. Extending a finite table
while allowing one failure obstructs a uniform test for all formulas.

\section{Definable levels and finite comparisons}\label{sec:setup}

\subsection{Levels named by ordinals}

Work in ambient ZFC. Fix a transitive set $B$ and form
\[
 D_0=B,\qquad D_{\xi+1}=\operatorname{Def}(D_\xi),\qquad
 D_\lambda=\bigcup_{\xi<\lambda}D_\xi
       \quad(\lambda\text{ a nonzero limit}),
\]
where $\operatorname{Def}(D)$ consists of the subsets of $D$
first-order definable over $(D,\in)$ with finitely many parameters
from $D$. For the empty domain put
$\operatorname{Def}(\varnothing)=\{\varnothing\}$. We use the
relative construction with $B$ as the initial level, in the sense
of Hajnal described by Mitchell \cite[\S1]{Mit}. Fix a limit ordinal $\delta$
with limit ordinals cofinal below it and a limit $\xi_*$ with
$\omega<\xi_*<\delta$. Set
\[
                 A_0=D_{\xi_*},\qquad M=D_\delta .
\]
For instance, $\delta$ may be the supremum of any strictly increasing
$\omega$-sequence of limit ordinals starting at $\xi_*$. No such
sequence is required as a parameter.

A \emph{cut} is any $D_\eta$ for a limit ordinal
$\xi_*\le\eta<\delta$. We use all such cuts, ordered by inclusion,
and write $I<P$ for strict increase. Our fixed parameters in $M$
are $B$ and $A_0$. Each level is transitive, and
$D_\eta\subseteq D_{\eta+1}$ since every element of $D_\eta$ is
defined as a subset using itself as a parameter. Also
$D_\eta\in D_{\eta+1}$. Thus $I<P$ implies $I\in P$. The ordinal
height $o(I)=I\cap\operatorname{Ord}$ is definable as a subset
of $I$ and belongs to every later cut. It strictly increases
with $I$ and serves as the name of $I$. There is no last cut,
and every element of $M$ belongs to some cut.

At a nonzero limit level, finite tuples, finite products, unions of members
and bounded separation on members are available. Each uses finitely
many definability steps above a level containing the inputs, with
bounded formulas absolute by transitivity. Cuts and $M$ contain
$\omega$ and compute finite syntax correctly. We code ordered pairs
by $\langle u,v\rangle=\{\{u\},\{u,v\}\}$.

\begin{lemma}\label{lem:cuts}
The cuts and the correspondence between cuts and their ordinal
names are uniformly first-order definable over $M$ from $B,A_0$.
\end{lemma}
\begin{proof}
For every nonzero limit $\beta$ the family
$H_\beta=\{D_\eta:\eta<\beta\}$ is definable over $D_\beta$
from $B$. First observe that for nonempty $E\in D_\beta$
one can check satisfaction over the set $E$ by one formula,
with the syntax as input. For any particular formula the tables
for the subformulas on assignments of the relevant finite arities
are obtained from finite products of $E$ by Boolean operations
and projections. They are available in $D_\beta$, and a single
formula verifies the finite list of tables. External induction
on the syntax gives correctness. Even at $\beta=\omega$ finite
ordinals are recognized as ordinals with no nonzero limit at or
below them, and each finite computation has a hereditarily finite
certificate.

Now test whether a nonempty set of levels is linearly ordered by
membership, starts with $B$, obeys the exact $\operatorname{Def}$
rule at consecutive entries, and takes unions of all earlier entries
at nonfirst entries without an immediate predecessor. The successor
test at the empty domain simply requires the next level to be
$\{\varnothing\}$. Otherwise we require both that each member have a definition and that
every formula with every parameter tuple have the exact defined
subset as a member. Inclusion in the predecessor is checked for each
candidate subset individually.
The test is first order by the preceding paragraph. The membership
order on the proposed history is externally well founded, so each
accepted history is a genuine
initial segment of the hierarchy.

Induct on nonzero limits $\beta$. Every history through a particular
$D_\eta$, $\eta<\beta$, belongs to $D_\beta$. This takes only
finite adjunctions for finite $\eta$. Otherwise write
$\eta=\lambda+n$ with $\lambda$ a nonzero limit and $n<\omega$.
By induction $H_\lambda\in D_{\lambda+1}$, and adjoining the
remaining finitely many entries gives the history. Thus membership
in some accepted history defines $H_\beta$, completing the
induction. No $D_\eta$ with $\eta\ge\beta$ can occur in a history
belonging to $D_\beta$, by transitivity and Foundation. Apply the
definition at $\delta$. Retain the entries at or above
$A_0$ having no immediate predecessor, and read their heights.
\end{proof}

Here and below, $\bar a\in I^{<\omega}$ can always be read as a
condition on one tuple. The existence in $M$ of a set of all such
tuples is unnecessary for the preceding argument.

\subsection{Finite comparison codes}

For $X=M$ or a cut, let $C_0^X(\bar v)$ be a fixed effective integer code for the atomic diagram
of a finite tuple in $(X,\in)$, including its length, all
equalities and all membership relations among its entries.
Allow the empty tuple. In the ambient universe define
\begin{equation}\label{eq:update}
 C_{h+1}^X(\bar v)=
 \operatorname{code}\bigl(C_h^X(\bar v),
                 \{C_h^X(\bar v,z):z\in X\}\bigr).
\end{equation}
Here $(\bar v,z)$ means that one coordinate is appended. At
fixed arity and depth only finitely many codes are possible, by
induction. For the second field use the sum of the corresponding
distinct powers of two, and combine the two fields by a recursive
pairing function on integers. For each fixed $h$, the graph of
$C_h^X$ is first-order definable over $X$ for tuples of variable
finite length. In the recursive step check the first field and,
for every integer, test membership in the second field against
existence of a one-coordinate extension giving that integer.
The passage from $h$ to the syntax of this definition is effective.

\begin{lemma}\label{lem:compare}
Equality of depth-$h$ codes, even across two domains, survives
deleting corresponding coordinates or applying a common permutation.
A code determines truth on the tuple for every formula of quantifier
rank at most $h$, by a uniform effective procedure.
\end{lemma}
\begin{proof}
Restrict or permute the atomic diagram. At a successor step transform
the first field and each extension code in the second field,
keeping the appended coordinate last. This gives exactly the
code for the transformed tuple. For truth evaluation rename bound
variables to fresh coordinates. Read atoms by following first fields,
use Boolean evaluation at connectives and, for an existential quantifier,
look for a second-field code satisfying the subformula with the new
coordinate appended. Each set of integer codes so searched is finite.
\end{proof}

For an increasing list $\mathbf W$ of $h$ cuts, called windows,
use the same recursion with successive quantifiers restricted
to those cuts. Start with $K_0=C_0^M$ and put
\begin{equation}\label{eq:windowcode}
 K_{h+1}^{W,\mathbf W}(\bar v)=
 \operatorname{code}\bigl(K_h^{\mathbf W}(\bar v),
                 \{K_h^{\mathbf W}(\bar v,z):z\in W\}\bigr)
\end{equation}
when $W$ precedes the list $\mathbf W$. The recursion makes
sense for any tuple in $M$ even if some entries lie beyond $W$. The first window is used
for the outermost extension. These codes can be computed starting
with the last window and working backwards.

\begin{lemma}[Verification for variable depth]\label{lem:trial}
There is a single first-order definition over $M$ of the window
code from a finite list of cuts and a tuple. This works also for
nondecreasing lists with repetitions. In particular, $C_h^A$ for
a cut $A$ is available uniformly in $h$ for tuples in $A$.
\end{lemma}
\begin{proof}
Take a cut $H=D_\gamma$ containing the entries of the tuple,
with all windows included in $H$. Since $\gamma<\delta$ and $\delta$
is a limit, $\gamma+n<\delta$ for every $n<\omega$. A tuple of elements of $H$
and its ordered pair with an integer are coded in $H$.
Use graphs on all such tuples in $H$. The atomic graph is a
subset of $H$ definable over $D_{\gamma+1}$ with parameter $H$,
so belongs to $D_{\gamma+2}$. Process the windows from last to first.
Each new graph is again a subset of $H$, defined from its predecessor,
$H$ and the current window by \eqref{eq:windowcode}. The tests
range over $H$, the given sets and integers, with finite arithmetic
certificates. Each step therefore costs at most one further level.
For fixed arity and step the set of possible values is finite,
so an integer for the second field always exists.

The resulting finite list of graphs lies in $M$. A single formula
checks the entire list, including totality on the indicated tuple
codes and exactness of both fields. Induction gives uniqueness for
fixed $H$, and the value on the input tuple is independent of $H$,
since only the prescribed windows contribute extensions.
For $C_h^A$ use $H=A$ and $h$ copies of $A$. The argument applies
to any such list, independently of the rules of a game. It supplies
no uniform definition of $C_h^M$ with $h$ variable.
\end{proof}

\section{The window games}
\label{sec:game}

At each turn the move is the ordinal name of a cut. Below
we identify the move with the cut itself, using Lemma~\ref{lem:cuts}.
The opponent chooses a cut $I$, the \emph{support}, once. Start at
$h=0$. Each trial has the following moves.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The defender chooses a cut $P>I$.
The opponent chooses $L>P$.
\item Put $W_0=L$. For $1\le j\le h$ the defender
chooses $B_j>W_{j-1}$ and then the opponent
chooses $W_j>B_j$.
\item With $\mathbf W=(W_1,\ldots,W_h)$ test
\begin{equation}\label{eq:game}
\begin{aligned}
 &\forall\bar a\in I^{<\omega}\ \forall x\in L\
       \exists y\in P\ \forall i\in I\ \exists n<\omega\\
 &\qquad K_h^{\mathbf W}(\bar a,y,w_{i,n})
            =K_h^{\mathbf W}(\bar a,x,w_{i,n}).
\end{aligned}
\end{equation}
On success increase $h$ by one. On failure
record one error and keep $h$ unchanged.
Begin the next trial with the same $I$.
\end{enumerate}
Here $w_{i,n}=\langle i,n\rangle$ and
\eqref{eq:windowcode} uses the selected cuts.
At zero there are no threshold moves.
For example, at depth one the defender chooses $P$, the
opponent chooses $L$, and the moves $B_1,W_1$ then specify the
one domain $W_1$ used for extensions. A trial involves finitely
many moves even though the test itself ranges over infinite sets.
There need be no simultaneous selection of all
the witnesses $y$. Only the cut $P$ has been
committed before the opponent's later choices.

Call this the \emph{common} rule. In the \emph{separate} rule
replace $\exists y\in P\ \forall i\in I\ \exists n<\omega$
by $\forall i\in I\ \exists y\in P\ \exists n<\omega$.
A strategy is a function on all legal finite histories at which
its player is to move, including histories inconsistent with
earlier prescriptions. Call a defender strategy \emph{perfect}
if it never fails on a play following it, \emph{finite-error}
if every such play has only finitely many failures, and
\emph{progressive} if every such play has infinitely many successes.
Each trial ends in finitely many moves. By Lemmas~\ref{lem:cuts}
and~\ref{lem:trial}, legality, trial boundaries and outcomes of a finite
history can all be verified over $M$ by a fixed formula. The counter
and the stages of each trial are checked by a finite record.

\subsection{Adequate bounds and correct windows}

For $P>I$ write $R_h(I,P)$ for the assertion
\begin{equation}\label{eq:true}
 \begin{aligned}
 &\forall\bar a\in I^{<\omega}\ \forall x\in M\
       \exists y\in P\ \forall i\in I\ \exists n<\omega\\
 &\qquad C_h^M(\bar a,y,w_{i,n})=C_h^M(\bar a,x,w_{i,n}).
 \end{aligned}
\end{equation}
For the separate rule use the simpler condition
\begin{equation}\label{eq:E}
 E_h(I,P):\quad
 \forall\bar a\in I^{<\omega}\ \forall x\in M\
 \exists y\in P\quad C_h^M(\bar a,y)=C_h^M(\bar a,x).
\end{equation}
Indeed, the separate version of \eqref{eq:true} gives \eqref{eq:E}
by taking any row and deleting the last coordinate. Conversely, for
a specified row $i$, apply \eqref{eq:E} to $(\bar a,w_{i,0})$
and interchange the last two coordinates by Lemma~\ref{lem:compare}.
Here $w_{i,0}\in I$ by finite closure. Thus $R_h$ implies $E_h$.
We say $P$ is \emph{adequate} for $(h,I)$ if it satisfies $R_h$
for the common rule or $E_h$ for the separate rule. Both conditions
are upward closed in $P$ and pass to smaller depths by first fields.

\begin{lemma}[A chain of bounds]\label{lem:chain}
Let $J_0<\cdots<J_d$ be cuts with
$E_{d-1-i}(J_i,J_{i+1})$ for $0\le i<d$. Then for every $i\le d$
and all tuples from $J_i$,
\begin{equation}\label{eq:chain}
 K_{d-i}^{J_{i+1},\ldots,J_d}(\bar v)=C_{d-i}^M(\bar v).
\end{equation}
\end{lemma}
\begin{proof}
At $i=d$ this is atomic correctness. Suppose the equality holds
at $i+1$. For a tuple from $J_i$ the induction hypothesis computes
the first field and all codes of its extensions by elements of
$J_{i+1}$. Condition \eqref{eq:E} says these exhaust the extension
codes over $M$. The reverse inclusion follows from $J_{i+1}\subseteq M$.
\end{proof}

\begin{lemma}[Control of a trial]\label{lem:control}
Assume that for every cut $J$ and every $r<h$ there is a $Q>J$
with $E_r(J,Q)$. After an announcement $P$ at depth $h$ the
defender can force success if $P$ is adequate. Otherwise the
opponent can force failure, whatever the prior history.
\end{lemma}
\begin{proof}
After $W_{j-1}$ choose $B_j$ with $E_{h-j}(W_{j-1},B_j)$.
Every legal $W_j$ then satisfies the same bound. The chain
starting at $L$ makes all windows correct on $L$ by
Lemma~\ref{lem:chain}, so adequacy ensures success.

If adequacy fails, choose a witnessing tuple and $x$ for its
failure. Take $L>P$ containing $x$. At step $j$ the opponent
chooses $W_j$ above both $B_j$ and a cut $Q$ witnessing
$E_{h-j}(W_{j-1},Q)$. Again the comparison is correct on $L$,
now for every proposed answer to the failed requirement.
The same chain works for every $y,i,n$ because \eqref{eq:chain} holds
simultaneously on all tuples from $L$. For the separate rule, agreement
on even one row would give
the missing match after deletion. The same argument at $h=0$
needs no windows. All choices can be made externally.
\end{proof}

\section{The subset test and the theories detected by play}

\subsection{A local dichotomy}\label{sec:local}

For cuts $I<P$ put
\[
       Q(I,P)=\{v\in P:v\subseteq I\},\qquad
       \PP^M(I)=\PP(I)\cap M .
\]
The first set belongs to $M$ by bounded separation. The second
notation is external and carries no such presupposition. The next
lemma isolates the part of our argument specific to the relative
hierarchy.

For comparison, the acceptability condition of Schlutzenberg and
Trang \cite[Definition~2.3]{ST} for $\mathcal J$-structures over a
base requires a surjection onto an earlier segment when certain new
subsets of a product of finite-sequence spaces occur. Here we only
need to enumerate traces on $I$, and the enumerating map may occur
anywhere in $M$. We prove this directly for the $\Def$-hierarchy.
We assume neither acceptability nor an internal well-order of $B$.

\begin{lemma}[Enumeration of traces]\label{lem:traces}
If $u\in\PP^M(I)\setminus P$, there is a surjection
$e:I\longrightarrow Q(I,P)$ belonging to $M$.
\end{lemma}
\begin{proof}
Choose a cut $T$ containing $P$ and $u$ as elements. Let $H$ be the
set of elements uniquely definable over $(T,\in)$ from $u$ and
finitely many elements of $I$. Then $I\subseteq H$, $u\in H$,
and $H$ is closed under unique definitions over $T$ using finitely
many parameters from $H$, by substitution. In particular $B\in H$
and $B\subseteq H$.

\emph{Elementarity.} Suppose there is a nonempty finite-arity
relation definable over $T$ with parameters in $H$ having no tuple
all of whose coordinates belong to $H$. Among all counterexamples
of all finite arities choose one meeting
$D_\eta^m$ for the least possible $\eta$, where $m$ is its arity.
The least level meeting this relation is uniquely definable in $T$
from $B$ and the parameters of the relation by the proof of
Lemma~\ref{lem:cuts}. Thus
$D_\eta\in H$. It cannot be the base, and a finite tuple at a limit
level would already occur earlier. Hence $\eta=\xi+1$, and the
predecessor $D_\xi$ also belongs to $H$.

Fix a witnessing tuple and a formula defining each coordinate over
$D_\xi$ with a finite parameter tuple. With these formulas fixed,
consider all tuples of parameters in $D_\xi$ for which the resulting
subsets of $D_\xi$ form a witness. This relation is definable over
$T$ from $D_\xi$ and the old parameters, by relativizing the formulas
to $D_\xi$. Each resulting subset exists in $D_{\xi+1}$. The
parameter relation is nonempty. It meets the earlier level $D_\xi$,
so minimality applies even if its arity has increased. It has a tuple
from $H$. If no parameters occur, the empty tuple already suffices. Unique definability then puts
all coordinates of a witness in $H$, a contradiction. This proves
$H\prec T$ by the Tarski--Vaught criterion.

\emph{Collapse.} Let $\pi:H\to N$ be the transitive collapse.
By membership induction $\pi(i)=i$ for every $i\in I$, since $I$
is transitive and $I\subseteq H$. Hence $\pi(u)=u$. We do not
need $I\in H$.
We check directly that the image of each level in $H$ is a genuine
level of the hierarchy. The base is fixed. For a level $F\in H$,
$H\cap F\prec F$ by relativization when $F$ is nonempty.
If $E=\Def(F)$ is a successor level in $H$, its predecessor $F$
belongs to $H$. For $F=\varnothing$ the collapse fixes
$\{\varnothing\}$ directly. Otherwise for $X\in E\cap H$ fix a
formula defining $X$ over $F$.
Elementarity gives parameters in $H\cap F$ for that formula.
After collapse the same formula defines $\pi(X)$ over $\pi(F)$.
Conversely any formula with such parameters defines a unique
subset of $F$ in $T$, hence one in $H$. This gives $\pi(E)=\Def(\pi(F))$.
At a noninitial limit level $E\in H$, every $X\in E\cap H$
lies in an earlier level in $H$ by elementarity. Hence $\pi(E)$
is the union of the images of earlier levels in $H$, again a level.
These arguments induct on the original levels.

Some level $E\in H$ contains $u$, again by elementarity.
Then $u\in\pi(E)$, and $u\notin P$ forces $\pi(E)>P$ in the
level order. In particular $P\subseteq N$.

\emph{The map.} Index elements $Y_i$ of $H$ by $i\in I$ using
codes for formulas and finite tuples from $I$, with $u$ as extra
parameter. Use $\varnothing$ when a code fails to define a unique
object over $T$. Finite closure of $I$ ensures every element occurs.
Put
\[
 e(i)=
 \begin{cases}
     Y_i\cap I &\text{if }Y_i\cap I\in P,\\
     \varnothing&\text{otherwise}.
 \end{cases}
\]
The graph belongs to $M$. Indeed take a later cut containing
$T,I,P,u$ as elements. Ordered pairs of inputs and outputs lie
in that cut. Its uniform satisfaction test for the set $T$ from
Lemma~\ref{lem:cuts} defines the graph as a subset of the cut,
so the next definability step suffices. For $v\in Q(I,P)$, use
$P\subseteq N$ to take $Y_i$ with $\pi(Y_i)=v$. Since each
element of $I$ is fixed, for $t\in I$ we have
$t\in Y_i\iff\pi(t)\in\pi(Y_i)\iff t\in v$. Thus $Y_i\cap I=v$.
The second clause in the definition of $e$ keeps its range inside
$Q(I,P)$ even when a trace falls outside $P$.
\end{proof}

\begin{theorem}[Depth zero]\label{thm:zero}
For every $I<P$ the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\PP^M(I)\subseteq P$.
\item There is no surjection in $M$ from $I$ onto $Q(I,P)$.
\item $R_0(I,P)$ holds.
\item For every $x\in M$ there are $y\in P$ and $d\in I$ such that
\begin{equation}\label{eq:bit}
 \forall r\in I\setminus d\ \exists n<\omega\quad
 (w_{r,n}\in x\ \longleftrightarrow\ w_{r,n}\in y).
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
Under (i), a surjection $e$ as in (ii) would miss
$\{i\in I:i\notin e(i)\}$, which is in $M$ by bounded separation.
The reverse implication follows from Lemma~\ref{lem:traces}.

For (i) to (iii), take $y=x$ if $x\in I$. Otherwise take
$y=(x\cap I)\cup\{I\}$. This is in $P$ by (i) and finite closure,
and outside $I$ by transitivity and Foundation. Both $x$ and $y$
are unequal to, and cannot belong to, any element of $I$.
They have the same members in $I$. Hence every required atomic
diagram agrees, even at every position of every row.
For (iii) to (iv) use the empty tuple and $d=\varnothing$.

Finally suppose a surjection $e$ exists. Form
\[
  x=\{w_{\langle i,j\rangle,n}: i,j\in I,\ n<\omega,\
                     w_{\langle i,j\rangle,n}\notin e(i)\}.
\]
This subset of $I$ lies in $M$ by bounded separation, using the
injective pair coding. Given $y\in P$, its trace $y\cap I$ belongs
to $P$ by bounded separation there. Choose $i$ with $e(i)=y\cap I$.
For any $d\in I$ the row $r=\langle i,d\rangle$ lies in $I$
and cannot lie in $d$, by Foundation. Every position on this row
disagrees. This contradicts (iv) and completes the proof.
\end{proof}

The separate rule behaves differently even at depth zero.
For every $I<P$, $E_0(I,P)$ holds. If $x\notin I$ and $\bar a$
is given, take $y=\{a_j:a_j\in x\}\cup\{I\}\in P$, listing just
the entries of $\bar a$ that belong to $x$. This gives the required
atomic diagram. If $x\in I$, take $y=x$. The separate rule can
then match each row by including its tag in the tuple.

The set $d$ in \eqref{eq:bit} can depend on the proposed answer.
Repetition of the diagonal along rows indexed by $\langle i,j\rangle$
is what permits these omissions. There is no claim about omissions
indexed by arbitrary external subsets of $I$.

\subsection{From bounds to set existence}

\begin{proposition}\label{prop:bounds}
For the separate rule, adequate bounds exist for every $h,I$ if
and only if $M\models\CT$. For the common rule the corresponding
theory is ZF.
\end{proposition}
\begin{proof}
Suppose $M\models\CT$. At each fixed $h$, work in $M$ with the
formula for $C_h^M$. The set $I^{<\omega}$ exists by finite
products, Replacement on $\omega$ and Union. Separate from
$I^{<\omega}\times\omega$ the pairs $(\bar a,c)$ such that
$C_h^M(\bar a,x)=c$ for some $x$. Collection bounds witnesses
for all these pairs by one set. Any cut $P>I$ containing the set
as an element gives $E_h(I,P)$.

Now suppose $M\models\mathrm{ZF}$. Work inside $M$ at fixed
$h,I$ using the fixed-depth formula for $C_h^M$. For every
$\bar a\in I^{<\omega}$ and $x\in M$ form the profile
\[
 F_{\bar a,x}: I\times\omega\longrightarrow\omega,\qquad
 F_{\bar a,x}(i,n)=C_h^M(\bar a,x,w_{i,n}).
\]
All realized pairs $(\bar a,F_{\bar a,x})$ form a set, by
Separation on the product of $I^{<\omega}$ and the power set of
$(I\times\omega)\times\omega$. By Collection there is a set
containing at least one witness $x$ for every realized pair.
By transitivity a cut $P>I$ containing this set as an element
works at all positions simultaneously. This uses no choice of
a distinguished witness for each profile.

Conversely suppose all $E_h$ bounds exist. For Separation fix a
formula $\varphi$ of quantifier rank $d$ and a cut $J_0$ containing
the set to be separated and all parameters as elements. Choose $d$
further cuts as in Lemma~\ref{lem:chain}. By Lemma~\ref{lem:trial}
the window graph on tuples of $J_d$ belongs to $M$. At the relevant
arity the finite set of realized codes on $J_0$ making $\varphi$
true also belongs to $M$, by Lemmas~\ref{lem:compare} and~\ref{lem:chain}
and finite closure. Bounded separation using the graph and this
finite set yields the desired subset. Tuple assembly in this test
can be bounded by $J_d$.

For Collection suppose $M\models\forall u\in a\ \exists v\
\varphi(u,v,\bar p)$. Put $a,\bar p$ in a cut $I$ and take $P$
with $E_{\qr(\varphi)}(I,P)$. Each witness can be matched in $P$
over $(u,\bar p)$, so $P\in M$ bounds all witnesses. The remaining
axioms of $\CT$ follow from transitivity, Foundation and the elementary
closure properties of the levels.

If all $R_h$ bounds exist, the preceding argument applies since they
imply the $E_h$ bounds. For $b\in I$ take $P$ with $R_0(I,P)$.
By Theorem~\ref{thm:zero} every subset of $b$ in $M$ belongs to $P$.
Thus $\PP^M(b)=\{x\in P:x\subseteq b\}\in M$ by bounded separation.
\end{proof}

\paragraph{A second route to Power Set.}
There is also a short proof of the global Power Set implication using
$R_1$ alone, independent of the trace enumeration. For each $I$, fix one $P$
with $R_1(I,P)$ before choosing $b\in I$ and $u\in M$ with
$u\subseteq b$. Put $s_t=\{\{i\}:i\in t\}$ for
$t=b,u$. Finite definability steps give $s_b\in I$ and $s_u\in M$.
Apply $R_1(I,P)$ to the parameter $s_b$ and the object $s_u$.
For each $i\in b$, the only singleton in $w_{i,n}$ is $\{i\}$,
including when $i=n$. Hence the rank-one formula
\[
      \exists z\, (z\in w\ \land\ z\in s_b\ \land\ z\in v)
\]
tests $\{i\}\in v$ at every position of row $i$. The common answer
$y\in P$ therefore gives $u=\{i\in b:\{i\}\in y\}\in P$ by bounded
separation. This proves the required bound on subsets of each
$b\in I$. Theorem~\ref{thm:zero} deals with subsets of $I$ itself
and requires only one atomic comparison per retained row.

\Needspace{8\baselineskip}
\begin{theorem}[Window games]\label{thm:game}
For each window rule the four conditions of Theorem~\ref{thm:summary}
are equivalent. If the corresponding theory fails, the opponent can
impose a fixed finite bound on the number of successes.
\end{theorem}
\begin{proof}
When the theory holds, choose the least adequate $P$ at every trial
and the least thresholds of Lemma~\ref{lem:control}. This works from
every trial boundary, regardless of the past. This restart property
will be used in Section~\ref{sec:finite}. Perfection implies
the finite-error condition, which implies progress.

Otherwise let $h$ be least such that some $I$ has no adequate $P$,
by Proposition~\ref{prop:bounds}. The opponent fixes this $I$,
plays arbitrarily at smaller depths and forces failure at every trial
at depth $h$ by Lemma~\ref{lem:control}. Its hypothesis holds by
minimality. The total number of successes is at most $h$, even if
that depth is never reached. For legal histories outside this
prescription one may specify the least legal move.
\end{proof}

In particular it suffices to impose the common rule at depth zero
and the separate rule thereafter to characterize ZF. Indeed, the
bounds in that case are $R_0$ and all $E_h$ for $h>0$, precisely
what the reverse implication of Proposition~\ref{prop:bounds} uses.
The proof of Theorem~\ref{thm:game} then applies without change.

\begin{example}[The rules differ even at countable height]\label{ex:strict}
Work first inside $L$. Here $L_{\omega_1}=H_{\omega_1}$.
Indeed all earlier constructible levels are countable, and a
hereditarily countable set is fixed by the collapse of a countable
elementary substructure of a sufficiently large limit level containing
its transitive closure pointwise and the set itself. Condensation
\cite[Lemma~13.17]{Jech} places the result in $L_{\omega_1}$.
This structure satisfies $\CT$. In particular a countable family
of witness requests has a countable collection of hereditarily
countable witnesses, and Separation preserves hereditary countability.
Power Set fails since every real is present but no member contains
all the reals.

Take a countable elementary substructure of $L_{\omega_1}$
containing $\omega^2$ as an element. It is transitive, since for each
nonempty member it contains a surjection from $\omega$ onto that
member, and contains every natural number. By condensation it is
$L_\delta$ for a countable $\delta$. In particular the statement
that no set collects exactly the subsets of $\omega$ transfers by
elementarity. Limit ordinals are cofinal
below $\delta$ by elementarity, so we may take $\xi_*=\omega^2$.
Returning to the ambient universe preserves truth in this set
structure. With $B=\varnothing$ the separate rule admits a perfect
strategy, whereas the common rule permits the opponent to prevent
even the first success. For if $R_0(I,P)$ held for $\omega\in I$,
Theorem~\ref{thm:zero} and bounded separation on $P$ would give
$\PP^M(\omega)\in M$.
\end{example}

\section{Recovering truth from window strategies}\label{sec:truth}

Fix either rule and assume its corresponding theory holds.
Let $\Sat_M(e,\bar a)$ denote external satisfaction for membership
formulas, for a code $e$ and an appropriate finite assignment $\bar a$.
We use predicates for graphs of strategies and class functions.
Definability allows the fixed parameters $B,A_0$. No instance
of Separation or Collection in an expanded language is assumed.

\begin{lemma}[Safe announcements]\label{lem:safe}
Fix a progressive defender strategy $S$. For every $h,I$ there is
a reachable history ending just after the announcement of a cut
$P$ at $(h,I)$ such that all completions of this trial following $S$
succeed. The least cut $b(h,I)$ admitting such a history is adequate
and is uniformly first-order definable in $(M,S)$.
\end{lemma}
\begin{proof}
Starting at $I$, progress guarantees arrival at $h$. If there were
no safe announcement there, every reachable announcement at this
depth could be followed by a finite losing completion consistent
with $S$. After failure the depth stays fixed. Choosing such
completions recursively in the ambient universe would give a play
with only $h$ successes.

Reachability is legality together with agreement with $S$ on all
recorded defender moves. Safety excludes a finite losing completion
with the same agreement. Both are first-order tests over $(M,S)$
by Lemmas~\ref{lem:cuts} and~\ref{lem:trial}. Minimize the ordinal
height of the announcement, with no need to order the histories.
By Proposition~\ref{prop:bounds} and Lemma~\ref{lem:control},
any inadequate announcement would admit a losing completion.
\end{proof}

\begin{lemma}[Upper bounds suffice]\label{lem:major}
Any cut-valued function $b'$ on the pairs $(h,I)$ with
$b'(h,I)\ge b(h,I)$ uniformly defines $\Sat_M$ over $M$.
\end{lemma}
\begin{proof}
Given a formula of quantifier rank $d$ and an assignment, let
$J_0$ be the least cut containing all its entries. Form the finite list
\[
                  J_{i+1}=b'(d-1-i,J_i)\qquad(i<d).
\]
It belongs to $M$ by finite closure and its recursion is verified
by one formula with predicate $b'$. At each step
$E_{d-1-i}(J_i,J_{i+1})$ holds by upward closure. Thus
Lemma~\ref{lem:chain} applies. Verify the window code at the assignment
using Lemma~\ref{lem:trial}, then decode truth by Lemma~\ref{lem:compare}.
All syntax and integer computations have finite certificates, including
the case $d=0$.
\end{proof}

\begin{theorem}[Truth and strategies]\label{thm:truth}
Every progressive window strategy uniformly defines $\Sat_M$.
Conversely, $\Sat_M$ uniformly defines a perfect strategy.
Consequently a predicate on $M$ suffices to define some progressive
strategy if and only if it suffices to define $\Sat_M$, allowing
parameters from $M$.
\end{theorem}
\begin{proof}
Apply Lemmas~\ref{lem:safe} and~\ref{lem:major}. Conversely the
code of a defining formula for $C_h^M$ is obtained effectively
from $h$ by \eqref{eq:update}. Thus the codes of formulas for
$E_h$ and $R_h$ can be generated as well. Use $\Sat_M$ on these
ordinary formulas to select the least adequate announcement and
then the least legal threshold witnessing $E_{h-j}$ over $W_{j-1}$
at each step. This defines a strategy on every legal history.
Perfection follows from Lemma~\ref{lem:control}. The last assertion
follows by substituting definitions.
\end{proof}

\begin{corollary}[No definable upper estimate for the safe cuts]
\label{cor:majorant}
No progressive window strategy is first-order definable over
$M$ with parameters. Even a uniformly definable
function giving an upper bound on the least safe
cut for each $(h,I)$ is impossible. For every
fixed $k$ there is a first-order
definition with parameters of a strategy succeeding
through depth $k$.
\end{corollary}
\begin{proof}
Either of the first two definitions would give
a first-order definition $T(n,\bar a,\bar p)$
of full satisfaction for $M$ with parameters
$\bar p$. The usual diagonal argument for
Tarski's undefinability theorem \cite{Tarski} applies directly.
Form the ordinary formula
\[
          \chi(z,\bar u)\ \equiv\
          \neg T(z,\langle z,\bar u\rangle,\bar u),
\]
where the assignment is coded as the tuple
with initial entry $z$ followed by the entries
of $\bar u$. Evaluate at the code of $\chi$ and
$\bar u=\bar p$. The defining property of $T$
gives a contradiction. For fixed $k$ expand
the finitely many formulas in the construction
of Theorem~\ref{thm:truth} directly in the
definition. No satisfaction predicate is needed
for these finitely many depths.
\end{proof}

\section{A game that retains the last accepted cut}\label{sec:persistent}

\subsection{Two moves per trial}

In the \emph{persistent game} the opponent names a cut $L$ and
the defender answers with $P>L$. Initially $h=0$ and there is no
stored cut. The first trial always succeeds.
On success store $A=P$ and increase the number $h$ of successes by one.
On failure retain both $A$ and $h$. After the first trial every
challenge must satisfy $L>A$. At a state $(h,A)$ compare
\begin{equation}\label{eq:persist}
       C_h^A(\bar a)=C_h^P(\bar a)\qquad(\bar a\in A^{<\omega}).
\end{equation}
In the version with the subset test require also
\begin{equation}\label{eq:sub}
       \forall b\in A\ \forall x\in P\quad(x\subseteq b\ \longrightarrow\ x\in A).
\end{equation}
Success means that every required test passes. Both versions use
only ordinal moves and have uniform first-order verification of
finite histories by Lemmas~\ref{lem:cuts} and~\ref{lem:trial}.

Call $A$ \emph{$k$-good} if \eqref{eq:persist} holds at depth $k$
with $M$ in place of $P$, and, when required, \eqref{eq:sub} holds
with $M$ in place of $P$. Goodness passes to smaller depths.
For fixed $k$ it is first-order definable over $M$.

\begin{lemma}[Cofinal reflection along cuts]\label{lem:good}
There are arbitrarily high $k$-good cuts for every $k\ge 1$ exactly
when $M$ satisfies ZF in the version with the subset test, or $\CT$
in the version without it.
\end{lemma}
\begin{proof}
Assume the indicated theory. Fix $k\ge1$ and start at any cut $J_0$.
Recursively take the least cut $J_{n+1}>J_n$ with
$E_{k-1}(J_n,J_{n+1})$, also requiring
$\PP^M(J_n)\in J_{n+1}$ when using the subset test.
Proposition~\ref{prop:bounds} and upward closure give such cuts.
For this fixed $k$ the operation is definable over $M$ by ordinary
formulas. Every finite iteration exists there, and Replacement on
$\omega$ collects the unique iterates. This step uses the ordinal
order of the cuts and requires no sequence of arbitrary choices in $M$.

By Union, $A=\bigcup_{n<\omega}J_n$ belongs to $M$. It is the
level at the supremum of their indices, which is below $\delta$
since $M\notin M$. Thus $A$ is a cut. Induct on $r\le k$ to get
$C_r^A=C_r^M$ on tuples in $A$. The base is atomic. At a successor,
put the tuple in some $J_n$. Every extension code at the preceding
depth over $M$ is realized using $J_{n+1}$, by the chosen bound and
projection to smaller depths. The induction hypothesis identifies
these codes and the first field in $A$. When required, each subset
in $M$ of a member of $J_n$ belongs to $J_{n+1}$ by transitivity
and the power set requirement. This proves goodness.

Conversely, for Separation choose a good cut containing the data
and correct up to the rank of the formula. Evaluate the formula
over this cut, using bounded relativization in $M$. For Collection
applied to $\varphi$ use a cut containing the data and correct
through rank $\qr(\varphi)+1$. Each existential assertion for an
input is true there and any resulting witness is correct in $M$
by Lemma~\ref{lem:compare}. The cut itself bounds the witnesses.
With the subset test, all subsets in $M$ of a given $b$ are in
a good cut containing $b$, so bounded separation yields $\PP^M(b)$.
The other axioms follow as in Proposition~\ref{prop:bounds}.
\end{proof}

\begin{theorem}[Persistent games]\label{thm:pers}
The four conditions of Theorem~\ref{thm:summary} are equivalent for
each persistent game. If all cuts above some $I$ fail to be $k$-good
for a fixed $k\ge1$, the opponent can limit the number of successes
to $2k-1$.
\end{theorem}
\begin{proof}
When the indicated theory holds, with $h$ successes so far, choose
the least $(h+1)$-good $P>L$, starting with $h=0$. The stored cut
after $h\ge1$ successes is $h$-good. Both comparison codes therefore
agree with those in $M$ at depth $h$, and any required subset
test passes. This perfect strategy is uniformly definable from
$\Sat_M$ by generating the fixed-depth formulas for goodness.
For each fixed finite number of successes these formulas can
instead be expanded directly.

If the theory fails, take $I,k$ as in the statement by
Lemma~\ref{lem:good}. Always challenge above $I$. If $k$ successes
are reached then $A$ fails $k$-goodness. If a required subset of
some $b\in A$ is missing from $A$, repeatedly choose $L>A$
containing that subset. No further success is possible.

Otherwise let $1\le r\le k$ be the least rank of a code discrepancy
between $A$ and $M$ on a tuple $\bar a$ from $A$. The first fields
agree, and every extension by an element of $A$ has the correct
rank-$(r-1)$ code. Thus there is an $x\in M$ whose extension code
at that rank is absent from the second field in $A$. Here minimality
ranges over all tuple lengths and all tuples in $A$.
Repeatedly
challenge with $L>A$ containing $x$ until a success occurs, if ever.
That success requires equality at depth $h\ge r$, hence at $r$.
Since $x\in P$, the code $C_{r-1}^P(\bar a,x)$ must then differ
from $C_{r-1}^M(\bar a,x)$. For $r=1$ this is impossible. Otherwise
the new stored cut has a discrepancy at strictly smaller rank, or
a missing subset can be used to stop all further progress. Each
additional success thus yields a strictly smaller positive discrepancy
rank, allowing at most $k-1$ more successes. This is an upper
bound only. Witnesses for this opponent strategy may be fixed
in the ambient universe.
\end{proof}

\subsection{What a successful history certifies}

\begin{theorem}[Correctness of stored cuts]\label{thm:recover}
For any progressive strategy in either persistent game, every
reachable state $(h,A)$ with $h\ge1$ has $A$ $h$-good. In particular
such a strategy uniformly defines $\Sat_M$.
\end{theorem}
\begin{proof}
From any reachable state the next successful answer can be forced
above any specified bound. Simply keep the challenge above that
bound and $A$ until success. Progress applies after every reachable
history, since an infinite continuation with no more successes would
contradict it. With the subset test this proves closure of $A$ under
all required subsets, by forcing a successful answer containing
any proposed missing subset.

Prove rank-$r$ correctness simultaneously for all reachable states
with $h\ge\max(1,r)$. Atomic correctness starts the induction.
For $r\ge1$ the first fields agree by induction, and all extensions
inside $A$ give genuine codes at rank $r-1$. For the reverse
inclusion take $x\in M$ and obtain a next successful answer $P$
containing $x$. The state $(h+1,P)$ is reachable, so its rank-$(r-1)$
code for $(\bar a,x)$ is correct by induction. Equality
\eqref{eq:persist} projected to depth $r$ puts this code in the
second field for $\bar a$ in $A$.

Given $(e,\bar a)$, seek a finite history following the strategy
ending in a success with $h\ge\max(1,\qr(e))$ and all entries of
$\bar a$ in $A$. Here $\qr(e)$ is the rank of the coded formula.
An initial challenge containing the assignment and subsequent
progress guarantee such a history. Every such $A$ answers the
formula correctly. Use the uniform test for satisfaction over the
set $A$ from Lemma~\ref{lem:cuts}. This proves the last assertion.
\end{proof}

\Needspace{11\baselineskip}
\section{Finite evidence from a strategy}\label{sec:finite}

A stronger requirement than first-order recovery is that a finite
fragment of the strategy suffice to certify each true instance.
For a nonempty family $\mathcal S$ of strategies, say there is a
\emph{uniform finite certificate} if a single first-order formula
$F$ in the membership language, with fixed parameters independent
of $S$, satisfies
\begin{equation}\label{eq:cert}
 \Sat_M(e,\bar a)\quad\Longleftrightarrow\quad
 \exists f\subseteq S\ \bigl(f\text{ finite and }M\models F(e,\bar a,f)\bigr)
\end{equation}
for every $S\in\mathcal S$ and every valid input. Here $S$ denotes
its graph, so $f$ records positive answers at finitely many histories.
All such fragments belong to $M$. The test $F$ may quantify over
$M$ without restriction. This is a definability condition and
makes no assertion of an effective search for $f$. The order of
quantifiers is essential. The formula and its parameters are fixed
first, then $S$ and the input are given, and $f$ may depend on both.

The form of \eqref{eq:cert} parallels enumeration reducibility
\cite{FR}, where finite positive information is processed by a
computably enumerable operator on integers. Here the criterion
is first-order definability over $M$. Since strategies are total
on a definable domain, a negative answer to a query about a legal
history can also be witnessed by the actual, different move.
Certificates for truth and falsity are interchangeable by effective
negation of a formula with the same assignment.

\begin{theorem}[Separation by finite certificates]\label{thm:cert}
Assume the corresponding theory of Theorem~\ref{thm:summary}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In either persistent game both truth and falsity admit uniform
finite certificates for the family of all progressive strategies.
\item In either window game truth admits a uniform finite certificate for
all perfect strategies, but admits no uniform finite certificate
even for the family of all strategies making at most one error
on each play.
Consequently none exists for the family of all finite-error
strategies or for all progressive strategies.
\end{enumerate}
\end{theorem}
\begin{proof}
For (i), let $F$ ask for a history as in Theorem~\ref{thm:recover},
with every defender move recorded in $f$, and require that the
last accepted cut satisfies the formula. A history following $S$
uses only finitely many graph entries. Conversely, any history
certified by $f\subseteq S$ follows $S$, so its answer is correct.
Negating the test on the last cut certifies falsity.

For (ii), first consider what an arbitrary finite fragment permits.
Any finite legal partial function can be imposed on the particular
perfect window strategy of Theorem~\ref{thm:game} by overriding
its values there. At most as many
trials as there are entries are affected along a play, since each
history occurs at most once. The strategy resumes its guarantee
at every subsequent trial free of overrides.

To obtain the stronger bound of one error, call a finite legal partial function $g$ on defender histories
\emph{consistent} if it meets both of the following conditions.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The domain of $g$ is closed under taking earlier prefixes
at which the defender is to move.
\item For every legal history ending at a trial boundary, if all
defender moves in it are prescribed by $g$ and agree with $g$,
then all its trials succeeded.
\end{enumerate}
Both conditions are first-order over $M$ by Section~\ref{sec:game}.
Every finite fragment of a perfect strategy extends to such a $g$.
Add its prescriptions at all earlier defender prefixes.
Condition (a) concerns the domain alone. Even for a history
inconsistent with the strategy, the added values are the strategy's
instructions at its prefixes. Condition (b) only tests histories
that actually follow those instructions.

Conversely, extend any consistent $g$ by using the perfect strategy of
Theorem~\ref{thm:game} at all histories outside its domain.
Along a play of this extension consider the first defender turn
outside the finite domain. All previously completed trials succeeded
by (b). By (a) no subsequent defender history can return to the domain.
The trial containing the first outside turn may fail. Every later
trial succeeds by the restart property of the specified strategy.
Perfection from the start alone would not justify this inference. The extension makes at most one error on each play.

If $F$ existed for the family allowing one error per play, truth
would then be defined over $M$ by the ordinary formula
\[
 \exists g\,\exists f\,\bigl(g\text{ is a finite consistent table}
       \ \land\ f\subseteq g\ \land\ F(e,\bar a,f)\bigr).
\] A true instance yields such a witness by taking a
certificate from the perfect strategy and closing its domain as above.
In the other direction the one-error extension of $g$ forces truth
by \eqref{eq:cert}. This contradicts the diagonal argument in
Corollary~\ref{cor:majorant}.

For perfect window strategies alone there is a uniform finite
certificate. Every reachable announcement is safe. At each step
in the construction of Lemma~\ref{lem:major} take any reachable
announcement at the required depth and support. Include in $f$
the defender moves in the finitely many histories witnessing
these announcements. The verifier asks for the list of such histories
supported by $f$, with the prescribed depths, supports and successive
bounds. It evaluates the window code for that list. Every history
so verified follows the perfect strategy, hence every bound in the
list is adequate. Lemma~\ref{lem:chain} guarantees correctness.
\end{proof}

The negative argument applies to any relation on a definable domain of coded inputs
in place of $\Sat_M$. Uniform finite certification from all
one-error window strategies yields a first-order definition over
$M$ by the same elimination of $g$ and $f$. Conversely any relation
already definable over $M$ can use the empty fragment.

\begin{corollary}[Checking for counterexamples]\label{cor:alternation}
For either window rule under its corresponding theory, truth and
falsity have uniform definitions for all progressive strategies
of the following form for an ordinary first-order formula $V$.
\begin{equation}\label{eq:alternation}
 \exists f\subseteq_{\rm fin} S\quad
 \forall g\subseteq_{\rm fin} S\quad M\models V(e,\bar a,f,g).
\end{equation}
Here both variables range over finite fragments of the strategy
graph. Neither a single existential nor a single universal block
of such fragments suffices even for all one-error strategies.
\end{corollary}
\begin{proof}
For truth let $V$ require that among the lists of announcing
histories supported by $f$ as in the perfect case, at least one
decodes to true and has no announcement with a losing completion
supported by $g$. In checking a completion, use $g$ for the
defender moves after the announcement. Everything in this test
is first-order over $M$.

If the formula is true, the safe announcements of
Lemma~\ref{lem:safe} yield a list with the required answer that
survives every $g$. Conversely, fix $f$ satisfying
\eqref{eq:alternation}. There are only finitely many candidate
lists since each announcing history ends with a move recorded
together with its full preceding history in $f$, and the length
of the list is the quantifier rank. If every list decoding to true
contained an unsafe announcement, take one losing completion for
each such list. Their defender entries form a single finite fragment
$g\subseteq S$ defeating every candidate, a contradiction. Thus
one list consists of safe announcements and gives the correct
answer. At rank zero the empty list suffices for a true instance.
Use the negated input formula for falsity. A purely existential test would
contradict Theorem~\ref{thm:cert}, and a purely universal test
would give an existential test for the complementary answer.
\end{proof}

\Needspace{25\baselineskip}
\section*{AI use declaration}
OpenAI's ChatGPT assisted with developing arguments, checking proofs,
searching the literature and editing the exposition.

\end{document}